\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\kol}{\mathcal{K}}
\DeclareMathOperator{\tp}{top}
\DeclareMathOperator{\code}{code}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\title[The discrepancy of the Kolakoski sequence is unbounded]{The discrepancy of the Kolakoski sequence\\ is unbounded}
\author{Johnny Paglino}
\thanks{Independent. ORCID: \href{https://orcid.org/0009-0004-6768-9612}{0009-0004-6768-9612}.}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $h(n)$ be the number of 2s minus the number of 1s among the first $n$
terms of the Kolakoski sequence $1,2,2,1,1,2,1,2,2,1,\dots$. We prove that $h$
is unbounded. More precisely, the range
$W(N)=\max_{0\le n\le N}h(n)-\min_{0\le n\le N}h(n)$ satisfies
$W(N)>\frac{1}{6150}\log_2\log_2N$ for every $N\ge2$. The proof is elementary.
It uses the exact formula $(3n+h(n))/2$ for the end of the $n$-th run, a code
that recovers a position from heights along its iterated images, a counting
bound, and an average over scales.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Definitions and result}
The Kolakoski sequence
\[
  \kol=k_1k_2k_3\ldots=1,2,2,1,1,2,1,2,2,1,\ldots
\]
is the sequence over $\{1,2\}$ that begins with $1$ and equals its own sequence
of run lengths. That is, $k_1=1$, the runs of $\kol$ alternate between the
letters $1$ and $2$, starting with $1$, and run number $i$ has length $k_i$.

For $n\ge0$ define the \emph{height}, or \emph{discrepancy},
\[
  h(n)=\#\{i\le n:k_i=2\}-\#\{i\le n:k_i=1\}.
\]
So $h(0)=0$, $|h(n+1)-h(n)|=1$, and $h(n)\equiv n\pmod 2$. The \emph{range} of
$h$ up to $N$ is
\[
  W(N)=\max_{0\le n\le N}h(n)-\min_{0\le n\le N}h(n).
\]

\begin{theorem}\label{thm:main}
\textup{(a)} For an integer $B\ge1$ put $s=1024B$, $u_0=\ceil{\log_2(16(B+1))}$,
$u_{i+1}=64u_i+2$ for $0\le i<s-1$, $J=32u_{s-1}$ and $N_B=2^{4J+6}$. Then
$W(N_B)\ge B+1$.

\textup{(b)} For every $N\ge2$,
\[
  W(N)>\frac{\log_2\log_2N}{6150}.
\]
In particular $\sup_n|h(n)|=\infty$.
\end{theorem}

\subsection{What the theorem does not give}
The theorem is about the range of $h$, that is, about $|h|$. It does not say
that $h$ is unbounded above, or that it is unbounded below. It does not say that
the frequency of the letter $1$ exists, or that it equals $1/2$. The frequency
is $1/2$ if and only if $h(n)=o(n)$, and a lower bound for the range has no
bearing on this. The lower bound is also far below what is seen in computations.

\subsection{History and earlier work}
The sequence appears in a paper of Oldenburger~\cite{Oldenburger} of 1939 and
became known through a problem posed by Kolakoski~\cite{Kolakoski} in 1965.
Keane~\cite{Keane} asked whether the frequency of $1$ is $1/2$. This is open, and so
is the existence of the frequency. Chv\'atal~\cite{Chvatal} proved that the upper
density of the 1s, and that of the 2s, is at most $0.50084$; Rao~\cite{Rao}
improved the bound to $0.50008$.

Brent and Osborn~\cite{Brent1,Brent2,Brent3} define the same discrepancy, and state
that it is open whether it is $o(n)$. Numerical evidence suggests that $|h(n)|$
grows roughly like $\sqrt n$; a comment of Brent in~\cite{OEIS} gives
$|h(2^{64})|=836086974$, about $0.19\cdot2^{32}$. Chv\'atal~\cite{Chvatal}
observed that over the first $10^9$ terms the discrepancy oscillates over a range of
several thousand. The entries A088568 and A294449 of~\cite{OEIS} are about the
values and the records of $h$ up to sign; they mention no proof that $h$ is
unbounded. S\'e\'ebold~\cite{Seebold} conjectures (Conjecture~2 there) that $h$
takes every integer value. Theorem~\ref{thm:main} proves only a weak form of this,
$\sup|h|=\infty$. Mitchell, Walton and Whittaker~\cite{MWW} prove that there are
arbitrarily long smooth words with as many 1s as 2s; this concerns the
smooth words, of which the factors of $\kol$ are a subset, and not the
heights of $\kol$.

Three works are related to the method. Hammam~\cite{Hammam} studies the discrepancy
together with the iterates of $\sigma$. Della Corte~\cite{DellaCorte} studies
histories of parity, the parities of the lengths of iterated preimages of a prefix
(Lemma~13 and Conjecture~2 there). Cassaigne, Espinoza, Rigo and
Stipulanti~\cite{CERS} use a lift to the $2$-adic integers for the Thue--Morse word
in base $3/2$; they state that their results do not allow them to treat the
Kolakoski sequence.

For the rate in Theorem~\ref{thm:main} we need a polynomial bound for the
number of factors of $\kol$ of given length. Such bounds are known, and better ones
than ours: Dekking proved that the number of smooth words of length $n$ over
$\{1,2\}$ is bounded by a polynomial (see the introduction of~\cite{CH}), and
Cassaigne and Henry~\cite{CH} show that it is $O(n^{\rho+0.00023})$ with
$\rho=\log3/\log(3/2)\approx2.71$. Every factor of $\kol$ is smooth. We prove a
weaker bound with explicit constants (Lemma~\ref{lem:complexity}), to keep the
paper self-contained.

\subsection{The preprint of Liu and Liu}\label{sec:liu}
The proof given here was first made public on 18 December 2026
(Section~\ref{sec:availability}). A preprint of C.~Liu and C.~Liu~\cite{LL} is dated two
days later, 20 December 2026. Their Theorem~1 states that for every $M>0$ there is an
$L$ such that the set of starts $i$ with
$\max_{1\le\ell\le L}|h(i+\ell)-h(i)|>M$ has positive lower density. This implies that $h$
is unbounded, and it says more than Theorem~\ref{thm:main} about how often large local
differences occur. Their Theorem~2 states that the mean of
$\log(2+|h(i+\ell)-h(i)|)$ over $0\le i<N$ and $1\le\ell\le L$ has an upper limit in
$N$ that tends to infinity with $L$. They state no lower bound for $W(N)$ in terms
of $N$; they note that the length $L$ in their proof of Theorem~1 is explicit, so such a bound could be
drawn from it. They report complete Lean proofs of both theorems. Both works recover positions from heights along iterated images or preimages under
the run-end map.

To our knowledge, there was no earlier proof that $h$ is unbounded, and no earlier
lower bound for $W(N)$ that tends to infinity. Our search of the literature was not
exhaustive.

\subsection{Idea of the proof}\label{sec:idea}
Let $\sigma(n)$ be the position where run $n$ ends. Then $\sigma(n)=(3n+h(n))/2$, so
two positions with equal heights have images under $\sigma$ whose distance is exactly
$3/2$ times the old distance. If two positions $x<x'$ have equal heights at $I$
successive levels, then $(3/2)^I(x'-x)$ is an integer, so $2^I$ divides $x'-x$. Hence,
among $2^I$ consecutive positions, the heights along the $I$ levels, together with a
short word, determine the position (Section~\ref{sec:code}). There are few
possible records with small entries, so for most positions the height
maximum of a small window lies, on average over the levels, well below the maximum
of a large window (Section~\ref{sec:count}). We turn this into a statement
on averages of local maxima at two radii (Section~\ref{sec:transfer}).
Finally we add it up over many nested pairs of radii. The sum telescopes, so it is
at most the range of $h$ (Section~\ref{sec:proof}).

\section{Elementary facts}\label{sec:facts}

\subsection{Notation}
For $n\ge0$ let $\sigma(n)=k_1+\dots+k_n$; this is the position where run $n$ ends.
Since $k_i\in\{1,2\}$,
\begin{equation}\label{eq:sigma}
  \sigma(n)=n+\#\{i\le n:k_i=2\}=\frac{3n+h(n)}2 .
\end{equation}
We write $\sigma^j$ for the $j$-th iterate and put $r=3/2$. For integers $0\le a\le b$
let $\kol(a,b]=k_{a+1}\ldots k_b$, and let $[a,b]$ be the set of
integers $a,\dots,b$. For a finite nonempty set $S\subset\Z_{\ge0}$ let
$\tp(S)=\max_{t\in S}h(t)$.

\begin{lemma}[Expansion]\label{lem:expansion}
For $0\le a\le b$ the word $\kol(\sigma(a),\sigma(b)]$ is determined by the word
$\kol(a,b]$ and the height $h(a)$.
\end{lemma}

\begin{proof}
The word $\kol(\sigma(a),\sigma(b)]$ consists of the runs $a+1,\dots,b$ of $\kol$. Run $i$
has length $k_i$, and its letter is $1$ if $i$ is odd and $2$ if $i$ is even. So the
word is determined by $\kol(a,b]$ and $a\bmod2$, and $a\equiv h(a)\pmod2$.
\end{proof}

\begin{lemma}[Exact step]\label{lem:step}
For $0\le a\le b$,
\[
  \sigma(b)-\sigma(a)=r(b-a)+\tfrac12\bigl(h(b)-h(a)\bigr).
\]
In particular, if $h(a)=h(a')$, then $\sigma(a')-\sigma(a)=r(a'-a)$.
\end{lemma}

\begin{proof}
This is \eqref{eq:sigma} at $b$ minus \eqref{eq:sigma} at $a$.
\end{proof}

\begin{lemma}[Length control]\label{lem:length}
\textup{(i)} The map $\sigma$ is strictly increasing, $\sigma(0)=0$, and
$b-a\le\sigma(b)-\sigma(a)\le2(b-a)$ for $0\le a\le b$.

\textup{(ii)} Let $0\le a\le b$, $j\ge0$ and $B>0$. If
$|h(\sigma^i(b))-h(\sigma^i(a))|\le B$ for $0\le i<j$, then
\[
  r^j(b-a-B)\le\sigma^j(b)-\sigma^j(a)\le r^j(b-a+B).
\]
\end{lemma}

\begin{proof}
Part (i) holds because every $k_i$ is $1$ or $2$. For (ii) put
$D_i=\sigma^i(b)-\sigma^i(a)$. By Lemma~\ref{lem:step}, $D_{i+1}=rD_i+e_i$ with
$|e_i|\le B/2$. Hence
\[
  |D_j-r^jD_0|\le\frac B2\sum_{i<j}r^i=B(r^j-1)<Br^j.\qedhere
\]
\end{proof}

\begin{lemma}[Complexity]\label{lem:complexity}
For $\ell\ge1$ the number $p(\ell)$ of distinct factors of $\kol$ of length $\ell$ satisfies
$p(\ell)\le64\,\ell^5$.
\end{lemma}

\begin{proof}
\emph{Growth.} The runs of $\kol$ have length at most $2$, so $\kol$ has no factor
$111$. Hence $t$ consecutive letters contain at least $\floor{t/3}\ge(t-2)/3$ letters
$2$. By the \emph{expansion} of a factor $\kol(a,b]$ at its place we mean
$\kol(\sigma(a),\sigma(b)]$. If $b-a=t$, its length $t'$ is at least
$t+(t-2)/3=(4t-2)/3$, that is, $t'-2\ge\frac43(t-2)$. So the $s$-fold expansion of three
consecutive letters has length at least $2+(4/3)^s$.

\emph{Covering.} Let $s=\ceil{\log_{4/3}\ell}$, and consider an occurrence
$\kol(n,n+\ell]$ of a factor. Let $a\ge1$ be the index for which position $n+1$ lies in the
$s$-fold expansion of the letter $k_a$, that is,
$\sigma^s(a-1)<n+1\le\sigma^s(a)$. The $s$-fold expansion of
$k_{a+1}k_{a+2}k_{a+3}$ has length at least $\ell+2$. So the occurrence lies in the
$s$-fold expansion of $k_ak_{a+1}k_{a+2}k_{a+3}$.

\emph{Counting.} The factor is determined by
\begin{itemize}
\item the four letters $k_a,\dots,k_{a+3}$, with at most $16$ choices;
\item the parities of the left ends $\sigma^j(a-1)$ for $0\le j<s$, with at most $2^s$
  choices; by the proof of Lemma~\ref{lem:expansion} they determine the $s$ expansions;
\item the offset of $n+1$ in the $s$-fold expansion of $k_a$, with at most $2^s$
  choices, by Lemma~\ref{lem:length}(i).
\end{itemize}
Since $s<1+\log_{4/3}\ell$, we get
\[
  p(\ell)\le16\cdot4^s\le64\cdot4^{\log_{4/3}\ell}=64\,\ell^{\log_{4/3}4}\le64\,\ell^5,
\]
because $(4/3)^5=1024/243>4$.
\end{proof}

\section{A code for positions}\label{sec:code}

Fix integers $m\ge1$ and $I\ge1$. Put $L=3m$ and $T=2^I$, and fix an integer $c\ge0$. We
call $\{c,\dots,c+T-1\}$ the \emph{chunk} with start $c$. For $c\le x<c+T$ and $0\le j<I$
define
\begin{itemize}
\item the common window $\Lambda_j=[\sigma^j(c),\sigma^j(c+T+L)]$;
\item the individual window $\Omega_j(x)=[\sigma^j(x),\sigma^j(x+L)]$, which lies in
  $\Lambda_j$ because $\sigma^j$ is increasing;
\item the deficit $\delta_j(x)=\tp(\Lambda_j)-\tp(\Omega_j(x))$, an integer $\ge0$;
\item the code $\code(x)=\bigl(\kol(x,x+L];\,\delta_0(x),\dots,\delta_{I-1}(x)\bigr)$.
\end{itemize}

\begin{lemma}[Injectivity]\label{lem:code}
The map $\code$ is injective on $\{c,\dots,c+T-1\}$.
\end{lemma}

No assumption on the size of $h$ is made here.

\begin{proof}
Let $x<x'$ be in the chunk and suppose that $\code(x)=\code(x')$. We show by induction on $j$:
\begin{itemize}
\item[$(\mathrm a_j)$] for $0\le j\le I-1$, the words $\kol(\sigma^j(x),\sigma^j(x+L)]$ and
  $\kol(\sigma^j(x'),\sigma^j(x'+L)]$ are equal;
\item[$(\mathrm b_j)$] for $0\le j\le I$, $\sigma^j(x')-\sigma^j(x)=r^j(x'-x)$.
\end{itemize}
The statement $(\mathrm a_0)$ is part of the assumption, and $(\mathrm b_0)$ is trivial.

Let $j\le I-1$ and suppose that $(\mathrm a_j)$ and $(\mathrm b_j)$ hold. By $(\mathrm a_j)$,
\[
  \tp(\Omega_j(x))-h(\sigma^j(x))=\tp(\Omega_j(x'))-h(\sigma^j(x')),
\]
since both sides are the largest value of $\#2-\#1$ over the prefixes of the common word,
the empty prefix included. The window $\Lambda_j$ is the same for $x$ and $x'$, and
$\delta_j(x)=\delta_j(x')$, so $\tp(\Omega_j(x))=\tp(\Omega_j(x'))$. Hence
\begin{equation}\label{eq:equalheights}
  h(\sigma^j(x))=h(\sigma^j(x')).
\end{equation}
Now Lemma~\ref{lem:step} and $(\mathrm b_j)$ give $(\mathrm b_{j+1})$. If $j+1\le I-1$, then
$(\mathrm a_j)$, \eqref{eq:equalheights} and Lemma~\ref{lem:expansion} give
$(\mathrm a_{j+1})$.

By $(\mathrm b_I)$ the number $(3/2)^I(x'-x)$ is an integer. So $2^I$ divides $3^I(x'-x)$, and
therefore $2^I$ divides $x'-x$. But $0<x'-x<2^I$, a contradiction.
\end{proof}

\section{Counting}\label{sec:count}

\begin{lemma}\label{lem:count}
Let $m\ge16$ and $I=32\ceil{\log_2m}$. In every chunk, fewer than $T/2$ elements $x$ satisfy
$\sum_{j<I}\delta_j(x)\le I/16$. Consequently
\begin{equation}\label{eq:count}
  \sum_{x=c}^{c+T-1}\ \sum_{j<I}\delta_j(x)>\frac{T\,I}{32}.
\end{equation}
\end{lemma}

\begin{proof}
We count the possible codes with $\sum_j\delta_j\le I/16$. Such a code consists of a word
of length $3m$ and a vector of $I$ nonnegative integers with sum at most $I/16$.

\emph{Words.} By Lemma~\ref{lem:complexity},
$p(3m)\le64\cdot243\,m^5=15552\,m^5\le m^9$, since $m^4\ge65536$. And
$m\le2^{\ceil{\log_2m}}=2^{I/32}$ gives $m^9\le2^{9I/32}$.

\emph{Vectors.} For $0<z<1$ and $S\ge0$,
\[
  \#\Bigl\{v\in\Z_{\ge0}^I:\sum_jv_j\le S\Bigr\}
  \le z^{-S}\sum_{v\in\Z_{\ge0}^I}z^{\sum_jv_j}=z^{-S}(1-z)^{-I}.
\]
With $z=1/16$ and $S=I/16$ this is $2^{I/4}(16/15)^I<2^{3I/8}$, since $(16/15)^8<2$.

\emph{Total.} The number of these codes is less than
$2^{(9/32+3/8)I}=2^{21I/32}<2^{I-1}=T/2$, because $I\ge128$.

By Lemma~\ref{lem:code} the $T$ elements of the chunk have $T$ distinct codes. So fewer than
$T/2$ of them have $\sum_j\delta_j(x)\le I/16$, and more than $T/2$ have
$\sum_j\delta_j(x)>I/16$. This gives \eqref{eq:count}.
\end{proof}

Lemma~\ref{lem:count} also makes no assumption on the size of $h$.

\section{From chunks to averages over all positions}\label{sec:transfer}

For integers $b\ge0$, $y\ge0$ and $Y\ge1$ put
\[
  H_b(y)=\max\{h(t):t\in\Z_{\ge0},\ |t-y|\le b\},\qquad
  F_b(Y)=\frac1Y\sum_{0\le y<Y}H_b(y).
\]
If $b\le b'$, then $H_b\le H_{b'}$ and $F_b\le F_{b'}$.

\begin{lemma}\label{lem:transfer}
Let $B\ge1$, $m\ge\max(16,2B)$, $I=32\ceil{\log_2m}$, $T=2^I$, $R\ge T^2$ and $M\ge4T$ be
integers. Suppose that $W(\sigma^{I-1}(M))\le B$. Then
\begin{equation}\label{eq:transfer}
  \sum_{j<I}\bigl[F_R(\sigma^j(M))-F_m(\sigma^j(M))\bigr]\ge\frac I{256}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the chunks.} Use the chunks with starts $c=kT$ for
$0\le k\le\floor{M/T}-2$, and let $X$ be their union. Then
$|X|=(\floor{M/T}-1)T\ge M-2T\ge M/2$. We have $T\ge m^{32}$, so $3m<T$. For $x\in X$ in
the chunk with start $c$ we have $x+3m<x+T\le M$ and $c+T+L\le M$. So all windows $\Lambda_j$ and
$\Omega_j(x)$ lie in $[0,\sigma^j(M)]$. Write $\delta_j(x)$ for the deficit of $x$ in its own
chunk. By Lemma~\ref{lem:count},
\begin{equation}\label{eq:sumX}
  \sum_{x\in X}\sum_{j<I}\delta_j(x)>\frac{|X|\,I}{32}\ge\frac{M\,I}{64}.
\end{equation}

\emph{Step 2: a pointwise bound.} Fix $j<I$ and $x\in X$ with chunk start $c$, and let
\[
  Y_j(x)=\bigl[\sigma^j(x+m),\sigma^j(x+2m)\bigr)\cap\Z .
\]
Let $y\in Y_j(x)$. By Lemma~\ref{lem:length}(i), $\sigma^j(x+m)-\sigma^j(x)\ge m$ and
$\sigma^j(x+3m)-\sigma^j(x+2m)\ge m$. So $[y-m,y+m]\subseteq\Omega_j(x)$, and
$H_m(y)\le\tp(\Omega_j(x))$. On the other hand $y\in\Lambda_j$, and by
Lemma~\ref{lem:length}(i) the length of $\Lambda_j$ is at most
$2^j(T+3m)\le2^{I-1}\cdot2T=T^2\le R$. So $\Lambda_j\subseteq[y-R,y+R]$, and
$H_R(y)\ge\tp(\Lambda_j)$. Together,
\begin{equation}\label{eq:G}
  G(y):=H_R(y)-H_m(y)\ge\delta_j(x)\qquad\text{for all }y\in Y_j(x).
\end{equation}

\emph{Step 3: the size of $Y_j(x)$.} The points $\sigma^i(x+m)$ and $\sigma^i(x+2m)$ with $i<j$
lie in $[0,\sigma^{I-1}(M)]$, where $h$ has range at most $B$. By
Lemma~\ref{lem:length}(ii), $|Y_j(x)|\ge r^j(m-B)\ge r^jm/2$.

\emph{Step 4: multiplicity.} Fix $j$ and $y\ge0$. Since $\sigma^j$ is strictly increasing
and $\sigma^j(0)=0$, there is a unique integer $u\ge0$ with $\sigma^j(u)\le y<\sigma^j(u+1)$.
Then $y\in Y_j(x)$ if and only if $x+m\le u<x+2m$, that is, $u-2m<x\le u-m$. So $y$ lies in
$Y_j(x)$ for at most $m$ values of $x$.

\emph{Step 5: the sum over $x$.} We have $Y_j(x)\subseteq[0,\sigma^j(M))$, because
$x+2m\le M$. Put $\Delta_j=F_R(\sigma^j(M))-F_m(\sigma^j(M))\ge0$. By Steps 3, 2 and 4, in this
order, and since $G\ge0$,
\[
  \frac{r^jm}2\sum_{x\in X}\delta_j(x)
  \le\sum_{x\in X}|Y_j(x)|\,\delta_j(x)
  \le\sum_{x\in X}\sum_{y\in Y_j(x)}G(y)
  \le m\sum_{0\le y<\sigma^j(M)}G(y)
  =m\,\sigma^j(M)\,\Delta_j .
\]
By Lemma~\ref{lem:length}(ii) with $a=0$ and $b=M$, $\sigma^j(M)\le r^j(M+B)\le2r^jM$, since
$M\ge B$. So $\sum_{x\in X}\delta_j(x)\le4M\Delta_j$.

\emph{Step 6: the sum over $j$.} By \eqref{eq:sumX}, $4M\sum_{j<I}\Delta_j\ge MI/64$. This is
\eqref{eq:transfer}.
\end{proof}

The bound \eqref{eq:transfer} does not get worse with the level $j$. The set $Y_j(x)$ has
about $r^jm$ elements and the interval $[0,\sigma^j(M))$ has about $r^jM$ elements, so the factor
$r^j$ cancels, while the radii $m$ and $R$ and the multiplicity $m$ do not depend on $j$.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

\subsection{Parameters}
Fix an integer $B\ge1$. Put $s=1024B$ and $m_0=16(B+1)$, and for $0\le i<s$
\[
  u_i=\ceil{\log_2m_i},\qquad I_i=32u_i,\qquad T_i=2^{I_i},\qquad
  m_{i+1}=4T_i^2=2^{64u_i+2}.
\]
Then $u_{i+1}=64u_i+2$ for $0\le i<s-1$, as in Theorem~\ref{thm:main}(a). Further let
\[
  J=I_{s-1}=32u_{s-1},\qquad M_0=4m_s=2^{2J+4},\qquad M_l=\sigma^l(M_0)\ (l\ge0),\qquad
  N_B=2^{4J+6}.
\]

\subsection{Part (a)}
Suppose that $W(N_B)\le B$. We derive a contradiction.

\emph{Everything is below $N_B$.} For $0\le l\le2J-1$, Lemma~\ref{lem:length}(i) gives
$M_l\le2^lM_0\le2^{4J+3}$. Since $m_s=2^{2J+2}$, we get $M_l+m_s<N_B$.

\emph{Application of Lemma~\ref{lem:transfer}.} Let $0\le i<s$ and $0\le k<J$. We apply the lemma
with
\[
  (m,I,T,R,M)=(m_i,I_i,T_i,m_{i+1},M_k).
\]
Its hypotheses hold: $m_i\ge m_0\ge\max(16,2B)$; $m_{i+1}=4T_i^2\ge T_i^2$;
$M_k\ge M_0=4m_s\ge4m_{i+1}\ge4T_i$; and $\sigma^{I_i-1}(M_k)=M_{k+I_i-1}\le M_{2J-2}<N_B$, so
$h$ has range at most $B$ up to this point. With
\[
  \Delta^{(i)}(Y)=F_{m_{i+1}}(Y)-F_{m_i}(Y)\ge0
\]
we obtain $\sum_{j<I_i}\Delta^{(i)}(M_{k+j})\ge I_i/256$.

\emph{Sum over $k$.} Sum this over $0\le k<J$. Each index $l=k+j$ is at most $2J-2$ and occurs at
most $I_i$ times. So $I_i\sum_{l<2J}\Delta^{(i)}(M_l)\ge J\,I_i/256$, that is,
$\sum_{l<2J}\Delta^{(i)}(M_l)\ge J/256$.

\emph{Sum over $i$.} The radii are nested, so the sum over $0\le i<s$ telescopes:
\begin{equation}\label{eq:telescope}
  \sum_{l<2J}\bigl[F_{m_s}(M_l)-F_{m_0}(M_l)\bigr]\ge\frac{s\,J}{256}=4BJ .
\end{equation}

\emph{Contradiction.} Each bracket in \eqref{eq:telescope} is at most
\[
  \max_{[0,M_l+m_s]}h-\min_{[0,M_l]}h\le W(N_B)\le B .
\]
So the left side is at most $2JB<4BJ$, a contradiction. Hence $W(N_B)\ge B+1$.

\subsection{Part (b)}
\emph{A bound for $N_B$.} The recursion for $u_i$ gives
$u_{s-1}+\frac2{63}=64^{s-1}\bigl(u_0+\frac2{63}\bigr)$, and $u_0\le5+\log_2(B+1)$. Hence
\[
  \log_2N_B=4J+6=128u_{s-1}+6\le4\cdot64^s(u_0+1),
\]
and, with $s=1024B$,
\[
  \log_2\log_2N_B\le2+6s+\log_2\bigl(6+\log_2(B+1)\bigr)\le6144B+6B=6150B .
\]
Here we used $2+\log_2(6+\log_2(B+1))\le6B$, which holds for all $B\ge1$.

\emph{Large $N$.} The number $N_B$ increases with $B$. Let $N\ge N_1$, and let $B$ be the
largest integer with $N_B\le N$. Then $W(N)\ge W(N_B)\ge B+1$ and
\[
  \log_2\log_2N<\log_2\log_2N_{B+1}\le6150(B+1)\le6150\,W(N).
\]

\emph{Small $N$.} If $2\le N<N_1$, then $\log_2\log_2N<\log_2\log_2N_1\le6150\le6150\,W(N)$, since
$W(N)\ge1$.

So $W(N)>\log_2\log_2N/6150$ for every $N\ge2$. In particular $W(N)\to\infty$, and therefore
$\sup_n|h(n)|=\infty$. \qed

\begin{remark}\label{rem:nocomplexity}
Lemma~\ref{lem:complexity} is needed only for the rate. This remark is a sketch and is not
used above. If one replaces the bound for $p(3m)$ by the trivial bound $2^{3m}$ and takes
$I=5m$, then the count in Lemma~\ref{lem:count} still works, because
$2^{3m}\cdot2^{I/4}(16/15)^I<2^{I-1}$ for $m\ge4$. The rest of the proof goes through with
$m_{i+1}=2^{10m_i+2}$. Then $N_B$ is a tower of exponentials of height about $1024B$. This
shows that $h$ is unbounded without any information on the number of factors of
$\kol$, but only with $W(N)\ge c\log^*N$ for some constant $c>0$ and large $N$.
\end{remark}

\section{Availability and use of AI}\label{sec:availability}

\emph{Availability.} This paper is a rewritten version of a note that has been public since 18
December 2026 in the repository
\begin{center}
\url{https://github.com/paglijoh-code/kolakoski-results}
\end{center}
in the folder \path{results/discrepancy/range-theorem} (first commit
\texttt{6234882}, pushed on 18 December 2026, 01:01 UTC). The theorem and its constants have not changed since
then. Version 1.1 of the note (22 December 2026) made small corrections after an outside review.
Version 1.2 (23 December 2026) added a computation on other sequences, which is not part of this
paper. The folder also has programs that check the numerical constants and test intermediate
steps on the sequence itself; the proof does not depend on them.

\emph{Use of AI.} The result was discovered with AI research tools, directed by the author. The text of
this paper was written mainly by AI tools.

\emph{Checks.} The status paragraph of the note says of the theorem: ``Proved; independently refereed
(blind, twice); computations rerun.'' The referees were AI systems, not people. The author has
read the abstract and the overview of the argument, and relies on the formal proof described below for the
details. No person has checked the proof line by line, and there has been no peer review by a journal.

\emph{Formal proof.} The folder \path{lean} of the same repository has a Lean~4 proof of
Theorem~\ref{thm:main} with the rate stated here, and of all lemmas of its proof. The theorems are
\texttt{K\_range\_note} (part (a)) and \texttt{K\_rate} (part (b)) in
\path{KolakoskiCore/RangeRate.lean}, and \texttt{F4} (Lemma~\ref{lem:complexity}) in
\path{KolakoskiCore/RangeF4.lean}. The proof is checked by Lean's kernel and uses only Lean's three
standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The Lean files
were also written with AI tools. A clean rebuild of the whole project has not been done yet: the
files were checked in pieces, with parts of the build reused from earlier runs. The formal proof does
not cover Remark~\ref{rem:nocomplexity}. Details are in \path{lean/README.md}.

\end{document}